\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,booktabs}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Quaternionic path sums for random spanning forests},pdfauthor={Mack Grenfell},pdfsubject={Spanning forests, sums of squares and negative correlation},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\cD}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\mathsf T}
\newcommand{\detm}{\operatorname{Mdet}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Quaternionic path sums for\\[1pt]random spanning forests\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Let $e=uv$ be an edge of a finite graph in which deleting $u,v$
leaves no three disjoint edges. We prove a signed sum-of-squares
identity for the spanning forest Rayleigh difference of $e$ and
any other edge. The signs record the order and orientation of
pieces of a path. Two anticommuting quaternion units give the
identity for disjoint perturbations, and coefficient extraction
handles adjacent perturbations. A stronger inequality with real
diagonal and edge parameters is preserved by two-terminal
network substitution. This gives negative correlation for the
marked edge in the resulting networks.
\par\endgroup

\section{The marked edge}

Work with finite loopless graphs, allowing labelled parallel edges.
For edge variables $w$ let $w(A)=\prod_{g\in A}w_g$.
Write $Z_G=\sum_F w(F)$, over all acyclic edge sets, including the
empty set. At positive weights the probability of $F$ is $w(F)/Z_G$.
For two distinct edges $e,g$ the indicators of membership in the
forest are negatively correlated in the weak sense precisely when
\[
  \mathcal R_{eg}(Z_G)
    :=(\partial_{w_e}Z_G)(\partial_{w_g}Z_G)-Z_G\partial_{w_e}\partial_{w_g}Z_G
    \ \ge 0.
\]
The general sign question remains open. Erickson \cite{erickson}
proved a signed formula proposed by Wagner for series-parallel
graphs. In a companion note \cite{eight} we show that the formula
can fail on eight vertices. Here we give a condition under which
the formula holds, independent of the number of vertices.
Recent work on the sign question includes Purbhoo's proof for
adjacent edges \cite{purbhoo} and the connectivity inequalities
of Kortchemski \cite{kort}.

Take a graph $G$ with two distinct terminals $u,v$. Add an extra
edge $e=uv$ to form $G+e$. Let $c$ be the probability that $u,v$
are connected in the random forest of $G$. Conditioning on
whether $e$ can be added gives
\begin{equation}\label{eq:edge}
   Z_{G+e}=Z_G\big(1+w_e(1-c)\big),\qquad
   \mathcal R_{eg}(Z_{G+e})=Z_G^2\partial_{w_g}c .
\end{equation}

For $S$ a subset of a simple $u$--$v$ path, fix a reference
orientation of each nonempty edge component of $S$ and a reference
order on those components. If $R$ is any simple path from $u$ to
$v$ containing $S$, put
\[
  \eps_S(R)=\operatorname{sgn}(\text{component order along }R)
       \,(-1)^{\#\{\text{backwards components}\}} .
\]
The empty sign is one. Replacing the references multiplies the
signs for fixed $S$ by a single common sign. For a forest $F$
connecting $u$ to $v$, write $R_F$ for its terminal path. Set
\[
  T_S=\sum_{F:\,u\leftrightarrow v,\ S\subseteq R_F}
           \eps_S(R_F)\,w(F\setminus S).
\]
We use the term \emph{interior} for $G-\{u,v\}$.

\begin{theorem}\label{thm:main}
If the interior has matching number at most two, then for every
$g\in E(G)$,
\begin{equation}\label{eq:target}
   \mathcal R_{eg}(Z_{G+e}) =
        \sum_{S\ni g} w(S\setminus\{g\})\,T_S^2 .
\end{equation}
\end{theorem}

Here and below $S$ ranges over subsets of simple terminal paths.
To see Wagner's indexing, remove $g$ from a forest contributing to
$T_S$. Adding back $g$ together with $e$ creates exactly one cycle,
through both markers and $S\setminus\{g\}$. Conversely every eligible
forest in the signed formula of \cite[Conjecture~2.2]{erickson}
arises this way. Thus \eqref{eq:target} uses only the prescribed
monomials, with a sign depending on the cycle and selection.
For instance it works for every pair on at most seven vertices, and
for a marked edge within the part of size four in a graph obtained
from $K_{4,n}$ by adjoining that edge. In the latter case the
interior is $K_{2,n}$.

The component orientation and permutation rule already appears
in the seven-vertex computation of Erickson
\cite[Theorem~5.3.1 and \S5.3.1]{thesis}. Cutting the cycle at
$e$ gives the path convention here. Components attached to the
two ends have fixed position and orientation, so their treatment
affects only an overall sign for each selection. The proof below
establishes the rule for an infinite class by first proving a
polynomial identity with three sets of independent variables.

\section{Three sets of variables}

For each vertex take a real diagonal variable $d_i$. For each edge
$g$ take an adjacency $x_g$ and a second variable $\beta_g$.
Let $M$ have diagonal $d$ and off-diagonal entries
$M_{ij}=-\sum_{g:ij}x_g$. With $D_i=\partial_{d_i}$ put
\begin{equation}\label{eq:transform}
 P=\cD\det M,\qquad
 \cD=\prod_{g=ij}(1-\beta_g D_iD_j).
\end{equation}
Write $P^A$ for the same polynomial on deleting vertices in $A$,
retaining all other diagonals unchanged. Multiaffinity gives
$P^A=(\prod_{i\in A}D_i)P$. We use $P_i,P_{ij}$ for first and mixed
diagonal derivatives. Our path polynomials and terminal difference are
\begin{equation}\label{eq:path}
 V_S=\sum_{R\supseteq S}\eps_S(R)\,x(R\setminus S)P^{V(R)},
 \qquad N=V_\varnothing,\qquad \Delta=P_uP_v-PP_{uv}.
\end{equation}
Here $V(R)$ is the set of vertices of $R$. The sum runs over simple
terminal paths with specified edge labels. Equivalently, $N$ is
$\cD$ applied to the $uv$ cofactor of $M$. In the permutation
expansion one follows the open path from $u$ to $v$ in the
cofactor, with the signs of its negative entries cancelled by
the permutation sign. The remaining vertices give a complementary
determinant. Terms using a diagonal derivative on the path vanish.

\topic{The forest specialization}
The reference point for weights $w_g>0$ is
\begin{equation}\label{eq:ref}
  d_i=1+\sum_{g\ni i}w_g,\qquad x_g=\beta_g=w_g .
\end{equation}
Write $Z=Z_G$. At this point
\begin{equation}\label{eq:refids}
 P=Z,\qquad V_S=T_S,\qquad N=cZ .
\end{equation}
For the first identity use the rooted-forest expansion of
$\det(I+L_w)$, where $L_w$ is the weighted Laplacian.
Indeed, adjoining a cemetery vertex with one edge of weight $z_i$
from each $i$ gives $\det(\operatorname{diag}(z)+L_w)$ by the
matrix-tree theorem. Removing the cemetery vertex chooses one
root per tree, weighted by $z_i$.

In the expansion of $\cD$, a selected pair of derivatives forces
two roots in different trees. Join their trees by the selected
edge, with weight $-w_g$. A tree of the resulting forest has
either a single vertex root or a single negatively weighted
edge root. A tree on $m$ vertices contributes the factor $m-(m-1)=1$.
With additional prescribed roots at $A$, the same proof counts
forests with no two vertices of $A$ in the same tree, as each
prescribed root is the sole root of its tree. Thus $P^{V(R)}$
counts exactly the possible remainders after removing the edges
of a specified terminal path $R$. This proves \eqref{eq:refids}.
Related forest determinant transforms appear in
\cite[Theorem~3.2]{purbhoo}.

\begin{theorem}\label{thm:pin}
Under the matching hypothesis of Theorem~\ref{thm:main}, as an
identity in independent variables,
\begin{equation}\label{eq:sos}
          \Delta=\sum_S\beta(S)V_S^2.
\end{equation}
Moreover, for any reference weights $w>0$, any real $d,x$ and
any $\beta_g\ge x_g^2/w_g$,
\begin{equation}\label{eq:global}
                     c\,\Delta\ge N^2.
\end{equation}
Equality holds in \eqref{eq:global} at \eqref{eq:ref}.
\end{theorem}

We first prove \eqref{eq:sos} without any calculation on finite
examples. The link to the reference point will require a finite
identity on walks of at most seven vertices.

\section{Two imaginary directions}

Let $H$ be a real symmetric matrix on the interior vertices, with
no sparsity requirement. Write
\[
    F=\prod_{ij}(1-\beta_{ij}D_iD_j)\det H,\qquad
    D_aF=\left.\frac{d}{dt}F(H+taa^\tr)\right|_{t=0},
\]
where $\beta_{ij}$ is supported on the edges of a simple graph.
In this section a subscript that is a vertex denotes a diagonal
derivative and a vector denotes a rank-one derivative. For vectors
$a,z$, let $U_S(a,z)$ denote the analogue of $V_S$ on the interior.
Sum over all oriented simple paths $i$ to $j$, with endpoint
factor $a_i z_j$, ordinary step weight $-H_{kl}$, unit weight
for steps in $S$, and complementary factor $F^{V(R)}$. Include
a zero-step path for $i=j$. The references used for signs do not
depend on the endpoints. In particular
$U_\varnothing$ is the bilinear cofactor expression after applying
the interior operators.

\begin{lemma}\label{lem:interior}
If the support of the $\beta_{ij}$ has matching number at most two, then
\begin{equation}\label{eq:interior}
  (D_a F)(D_z F)-F D_aD_z F
      =\sum_S\beta(S)U_S(a,z)^2 .
\end{equation}
\end{lemma}

\subsection*{Disjoint edges}

First suppose the support consists of at most two disjoint edges.
Orient them and put $I_1=\mathbf i$, $I_2=\mathbf j$ in the
quaternions. For edge $r$ oriented from $k$ to $l$, add
$-t_r I_r$ to $H_{kl}$ and $t_r I_r$ to $H_{lk}$. Call the
Hermitian result $B$. We work initially with $B$ positive definite,
and set $\beta_r=t_r^2$.

We recall the short determinant argument to specify the order
of products. Represent $a+b\mathbf j$ for complex $a,b$ by
$\left(\begin{smallmatrix}a&b\\-\bar b&\bar a\end{smallmatrix}\right)$.
On positive definite quaternionic Hermitian matrices let $\detm B$
be the positive square root of the determinant of this complex
representation. It obeys Schur complementation by the ordinary
complex formula. In particular, with $i$ fixed, $C$ the complementary
principal submatrix and $b$ the off-diagonal row from $i$,
\[
  \detm B=(\detm C)(B_{ii}-b C^{-1}b^*),\qquad
  (\detm B)(B^{-1})_{i,\cdot}
     =(\detm C)\,(1,-b C^{-1})
\]
with $i$ placed first. An empty determinant is one.

Iterating the row formula yields for entry $ij$ a sum over simple
paths $i$ to $j$ of the ordered product of negative matrix entries
along the path times the complementary Moore determinant.
Substitution into the first formula expands the determinant into
cycles. A fixed point contributes its diagonal, a transposition
contributes $-|B_{kl}|^2$, and a longer cycle with its reverse
contributes minus twice the real part of the ordered product
of negative entries. Disjoint components multiply. These recurrences
also prove polynomiality on this open set.

The real part vanishes on products involving either single
imaginary unit or both of the distinct units once each.
Consequently the only changes in the determinant come from
transpositions, whose extra terms are $-t_r^2$. This gives
$\detm B=F$, also after small real symmetric perturbations,
and the analogous identity on every principal submatrix.

Write $A=[a\ z]$. For small $h,k>0$ the determinant of
$B+A\operatorname{diag}(h,k)A^\tr$, divided by $\detm B$,
is the Moore determinant of
$I+\operatorname{diag}(\sqrt h,\sqrt k)A^\tr B^{-1}A
\operatorname{diag}(\sqrt h,\sqrt k)$.
This follows by exchanging the two factors in the ordinary complex
determinant of an identity plus a product and taking positive
square roots. Comparing the coefficients of $h,k,hk$ in this
two-by-two determinant gives
\[
  (D_a F)(D_z F)-F D_aD_z F
        =\left|(\detm B)\,a^\tr B^{-1}z\right|^2 .
\]
In its path expansion choose the imaginary step on the edges
of $S$. Ordering these steps and reversing their orientations
produce precisely the sign $\eps_S$ for the indicated references,
by anticommutation. The four possible products
$1,\mathbf i,\mathbf j,\mathbf i\mathbf j$ form an orthonormal
basis. Thus the norm square is the right side of
\eqref{eq:interior}. Polynomial continuation removes both the
positive definiteness and the sign restriction on the variables
$\beta_r$.

\subsection*{From disjoint edges to matching number two}

Fix a monomial in the $\beta$ variables. On the left it comes from
a union of two matchings, one in each factor. On the right the
selected edges of $S$ are part of a simple path, while the remaining
edges of the monomial come from two matchings off the vertices
of $S$. Consequently both sides vanish unless the monomial
multigraph consists of doubled edges, even cycles and simple
paths. Any selection $S$ must be a union of entire path components
of this multigraph. There are at most two path components, since
one could take an edge from each in a matching.

A doubled edge deletes its two vertices from both factors.
An even cycle of length at least four deletes all its vertices
in both factors and contributes a multiplicity of two from the
alternating colourings. All signs for these deletions are positive.
In each remaining path component the internal vertices also
disappear from both factors. If the component is selected, it
must be traversed consecutively in both paths in the square.
Shorten it to a single selected step $ij$ between its endpoints.
Its orientation and position among the selected components are
preserved. All ordinary steps still use the real entries of the
reduced principal submatrix, including $-H_{ij}$ for a step
between these endpoints when the component is unselected.

When the component is unselected, alternate the two matchings
along its edges. After deleting internal vertices the two
possibilities act on the ordered pair of factors by
\[
 \begin{array}{ll}
 O_{ij}=-(D_iD_j\otimes1+1\otimes D_iD_j)
      &\text{for odd length},\\
 E_{ij}=D_i\otimes D_j+D_j\otimes D_i
      &\text{for even length}.
 \end{array}
\]
Here $D_i$ deletes vertex $i$. It commutes with the rank-one
derivatives, whose vectors simply restrict on deletion. On a
path sum it deletes the paths meeting $i$ and differentiates
the complementary minor in the other terms. Thus the operators
apply on both sides of the proposed identity.

If all lengths are odd we obtain exactly the squarefree coefficient
for the disjoint shortened edges, which was proved above. For
each even component insert
\[
  E_{ij}=O_{ij}+
  (D_i\otimes1+1\otimes D_i)(D_j\otimes1+1\otimes D_j).
\]
The extra term is ordinary total differentiation of the product
in the two endpoint diagonals. Group the expanded terms by the
subset of even components using this extra term. Those components
are necessarily unselected. The remaining terms in each group
are the disjoint-edge identity for the other components, followed
by these total derivatives. This proves Lemma~\ref{lem:interior}.

\section{Restoring the terminals}

Take $H$ to be the interior block of $M$ and combine parallel
edges by summing their $x$ and $\beta$ separately. Set
\[
 a_i=-M_{ui},\quad z_i=-M_{vi},\quad t=-M_{uv},\qquad
 A=D_a+\sum_i\beta_{ui}D_i,\quad B=D_z+\sum_i\beta_{vi}D_i .
\]
A missing edge gives a zero contribution. Direct expansion gives
\begin{equation}\label{eq:terminal}
 \begin{aligned}
 P&=(d_u-A)(d_v-B)F-2t U_\varnothing-(t^2+\beta_{uv})F,\\
 N&=U_\varnothing+tF,\\
 \Delta&=(AF)(BF)-F ABF+2tF U_\varnothing+(t^2+\beta_{uv})F^2 .
 \end{aligned}
\end{equation}
Indeed, before applying any operators, Schur complementation of
$H$ gives the first formula with $F=\det H$, $A=D_a$, $B=D_z$,
$\beta_{uv}=0$ and $U_\varnothing=a^\tr\operatorname{adj}(H)z$.
This holds by polynomiality also for singular $H$. Apply the
interior operators and then the operators at $u,v$. Terms with
two derivatives at the same terminal vanish. The second formula
separates the direct step from the other paths. The third follows
from the first by taking the diagonal difference.

Expand $(AF)(BF)-FABF$ bilinearly in $A,B$ and apply
Lemma~\ref{lem:interior} to each pair of directions, writing
$D_i$ as the rank-one derivative for the $i$th coordinate vector.
A choice $\beta_{ui}D_i$ selects the step $ui$ and forces the
first interior vertex to be $i$. A choice $\beta_{jv}D_j$
works at the other end in the same way. With a fixed selection,
appending these steps changes each sign by at most a common
factor $\pm1$. In fact any previously selected component meeting
the initial vertex must already come first and face away from
it, and the corresponding statement holds at the last vertex.
Joining an end to such a component preserves the other components'
relative order. The additional terms in \eqref{eq:terminal}
complete the empty square to $N^2$ and supply the direct selected
step. Expanding the combined parameters restores the individual
edge labels. This proves \eqref{eq:sos}.

\section{A finite identity on walks}

\begin{lemma}\label{lem:row}
For a simple terminal path $R$ on at most seven vertices,
\begin{equation}\label{eq:row}
        \sum_{S\subseteq R}\eps_S(R)T_S=Z .
\end{equation}
\end{lemma}

\begin{proof}
In a term indexed by $S$ and a forest $F$ contributing to $T_S$,
remove $S$ and call the resulting forest $D$. Every term with
this $D$ has weight $w(D)$ up to sign. Contract the components
of $D$. Then $R$ becomes a walk, possibly with repeated vertices
or loops, whose successive edges retain their position labels.
The possible $S$ correspond bijectively to simple paths from the
first vertex to the last using these position edges in either
direction. Indeed adjoining the edges of such a path to $D$
gives a forest, and the resulting terminal path in the original
graph uses all the adjoined edges. Conversely contraction of $D$
takes the terminal path in $F$ to exactly such a path. If the
terminals coincide after contraction, use only the empty path.

Two selected adjacent positions of $R$ must be consecutive on
the quotient path since the two edges share a vertex. Hence
the sign product is obtained by permuting the runs of consecutive
selected positions and negating once per reversed run.

Here is the entire finite calculation. Label successive vertices
of the walk by a word $w=(w_0,\ldots,w_{\ell-1})$ with $w_0=0$,
using the integers in order of first appearance. Generate the
words recursively by appending each integer from $0$ to
$1+\max w$. From the current vertex branch over each incident
position leading to an unvisited vertex. Start at $0$, with $0$
already visited. Traversing the edge from $w_{i-1}$ to $w_i$
records $i$, and the reverse traversal records $-i$.

Stop upon reaching $w_{\ell-1}$. In the recorded list retain only
the first entry of each run, starting a new run exactly when
successive absolute values differ by more than one. For the
retained list $j_1,\ldots,j_m$ add
\[
 (-1)^{\#\{r:j_r<0\}+\#\{r<s:|j_r|>|j_s|\}}
\]
to the total for the word. An empty list contributes $+1$.
The totals are as follows, with the full calculation also checked
by the Lean kernel in the accompanying \texttt{Walks.lean}.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$\ell$ & 2&3&4&5&6&7\\
\midrule
Words &2&5&15&52&203&877\\
Minimum total&1&1&1&1&1&1\\
Maximum total&1&1&1&1&1&1\\
\bottomrule
\end{tabular}
\end{center}
Using the last entry instead of the first gives the same sign,
as the runs have disjoint ranges of absolute indices. Thus each
$D$ contributes $w(D)$ and summation gives \eqref{eq:row}.
\end{proof}

The walk $(0,1,2,0,3,1,2,3)$ has total three. The vertex
restriction matters in this calculation. Under the matching
hypothesis every simple terminal path has at most seven vertices,
since six consecutive interior vertices would supply three
disjoint interior edges.

\topic{The mixed identity}
Multiply \eqref{eq:row} by $x(R)P^{V(R)}$ and sum over $R$.
Recall that $T_S$ always uses reference weights. We obtain
\begin{equation}\label{eq:mixed}
     \sum_S x(S) T_S V_S=ZN .
\end{equation}
At the reference point this gives $\sum_S w(S)T_S^2=cZ^2$.
For arbitrary data satisfying $\beta_g\ge x_g^2/w_g$, the
Cauchy--Schwarz inequality and \eqref{eq:sos} now give
\[
    Z^2N^2
    \le c Z^2 \sum_S \frac{x(S)^2}{w(S)} V_S^2
    \le c Z^2 \Delta.
\]
At the reference point $\Delta=c Z^2$ and $N=cZ$, giving equality.
This finishes Theorem~\ref{thm:pin}.

\section{From the terminal inequality to edges}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $u,v$ are disconnected in $G$, both sides vanish. Otherwise
$c>0$. Write
\[
     J(d,x,\beta,c)=\Delta-N^2/c.
\]
With $c$ and $w$ fixed, $J$ is nonnegative for all diagonals
and for $\beta_g=x_g^2/w_g$ on every edge, and vanishes at the
reference point. Hence there all $J_{d_i}=0$ and
$J_{x_g}+2J_{\beta_g}=0$. Now vary $w_g$ itself, following the
reference point and varying $c$ with it. Since $J$ remains zero
and $J_c=N^2/c^2=Z^2$, we get
\[
    0=J_{x_g}+J_{\beta_g}+Z^2\partial_{w_g}c,
    \qquad Z^2\partial_{w_g}c=J_{\beta_g}.
\]
To take the last partial derivative hold $x=w$ fixed.
Differentiating \eqref{eq:mixed} in $\beta_g$ gives
$\sum_S w(S)T_S\partial_{\beta_g}V_S=Z\partial_{\beta_g}N$.
Thus the derivatives of all $V_S$ in \eqref{eq:sos} cancel
the derivative of $N^2/c$ at the reference point. We are left with
\[
    J_{\beta_g}=\sum_{S\ni g}w(S\setminus\{g\})\,T_S^2 .
\]
Equation~\eqref{eq:edge} proves the claim at positive weights,
hence as a polynomial identity.
\end{proof}

\section{Replacing an edge by a network}

Call a graph with specified terminals admissible if
\eqref{eq:global} holds at all positive reference weights and all
real data with $\beta_g\ge x_g^2/w_g$, with equality at the reference
point. We consider networks with a path between the terminals.
The preceding differentiation up to $Z^2\partial_{w_g}c=J_{\beta_g}$
applies to any admissible network. Since increasing $\beta_g$
while keeping $x$ fixed stays in the allowed region,
$J_{\beta_g}\ge0$ at the reference point. This proves negative
correlation against the extra edge $e$ without requiring a signed
expansion on the larger graph.

\begin{theorem}\label{thm:sub}
Let $H$ be admissible with terminals $u,v$, and $L$ admissible
with terminals $a,b$. Replace a particular edge $ab$ of $H$ by
$L$, meeting the rest of $H$ only at $a,b$. The resulting network
is admissible with terminals $u,v$.
\end{theorem}

\begin{proof}
Let $c_L$ denote the reference connection probability of $L$.
Give the replaced edge of $H$ reference weight
$t=c_L/(1-c_L)$. Conditioning on the connection of $a,b$ in
$L$ gives the usual deletion and contraction alternatives for
that edge. More explicitly, a fixed exterior forest is compatible
with every separating forest of $L$, and with a connecting forest
exactly when its own components separate $a,b$. The ratio of
the connecting and separating weights of $L$ is $t$. Thus the
reference connection probability of $u,v$ in the new network
is $c_H$.

For arbitrary allowed data, give $L$ the actual interior diagonals
and use variables $U,V$ at $a,b$. Set $Q=(P_L)_{ab}$, the mixed
diagonal derivative, and first suppose $Q\ne0$. Define $s_a,s_b,x,\rho$
by
\[
 P_L=Q\big((U+s_a)(V+s_b)-x^2-\rho\big),
 \qquad N_L=Qx .
\]
Such numbers exist by multiaffinity and independence of $N_L$
from the two boundary diagonals. In particular
$\Delta_L=Q^2(x^2+\rho)$. Admissibility gives
\[
             c_L(x^2+\rho)\ge x^2,\qquad \rho\ge x^2/t.
\]
Thus $x,\rho$ are allowed adjacency and second parameter for the
replaced edge. Add $s_a,s_b$ to the actual exterior diagonals
at the two ends.

We verify that the full transform is $Q$ times the resulting
transform on $H$. For the uncorrected determinant, eliminate
the interior of $L$ by Schur complementation, first at generic
diagonals. Write $D$ for the exterior determinant without the
replaced edge, and let $D_x$ here mean its derivative with respect
to an added adjacency at $ab$, evaluated at zero. Use $D_a,D_b,D_{ab}$
here for its boundary diagonal derivatives. By expansion in the
two boundary rows, the result is a linear combination of
\[
                   D,\quad D_a,\quad D_b,\quad D_x,\quad D_{ab}.
\]
Indeed a symmetric off-diagonal change has quadratic coefficient
$-D_{ab}$, and its product with either diagonal change vanishes.
The coefficients in this expansion are the interior determinant
times $1,s_a',s_b',x',s_a's_b'-(x')^2$, where primes denote
the ordinary Schur increments. They can equivalently be read off
from the isolated two-terminal determinant and the boundary
cofactor. These are polynomial formulas, valid also at singular
interior blocks.

Interior diagonal derivatives act on these coefficients. If an
operator for $L$ also differentiates a boundary diagonal, that
derivative acts on the exterior polynomial in the display.
Equivalently it differentiates the isolated two-terminal polynomial
in $U$ or $V$ before extracting coefficients. Explicitly the
monomials $UV,V,U,1$ correspond respectively to
$D,D_a,D_b,D_{ab}$, and the boundary cofactor corresponds to
$D_x$. This correspondence commutes with boundary derivatives,
as $D_x$ is independent of both diagonals. Applying the operators
of $L$ therefore replaces the five coefficients by
\[
                Q\,(1,s_a,s_b,x,s_as_b-x^2-\rho).
\]
This is precisely the claimed replacement, including the term
$-\rho D_{ab}$. The exterior operators commute with all steps.
The same relation holds for terminal derivatives and for $N$,
by differentiating in an added adjacency at $uv$ and multiplying
by $-1/2$. Both terminals remain in the exterior, including when
one or both belong to $\{a,b\}$.

Consequently $\Delta$ and $N^2$ are both multiplied by $Q^2$,
proving the inequality. Varying the interior diagonals removes
the exception $Q=0$ by continuity, since the product of all
interior diagonals has coefficient one in $Q$. Equality at
reference data holds for every network by the prescribed-root
calculation in Section~2. Indeed $P_u=P_v=Z$ and
$P_{uv}=(1-c)Z$ there.
\end{proof}

In particular arbitrary iterated substitutions of networks
satisfying the matching hypothesis are permitted, always
retaining the outer terminals. The conclusion here concerns
the inequality and the sign of the edge covariance. The
signed path identity on the expanded graph is not required.

\noindent{\footnotesize OpenAI Codex developed the arguments and wrote
this preprint under Mack Grenfell's direction. Lean checks the bounded
walk calculation. The remaining arguments are written proofs.
No human mathematical verification or peer review is claimed.}
\end{document}